\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}

\begin{document}
\sloppy

\title{An admissible $232\,465\,000$-tuple with few long pairs, and $H_5\le 4\,817\,211\,684$}
\author{David Niedbala Giraudin}
\address{Independent researcher, Meaux, France}
\urladdr{\href{https://orcid.org/0009-0009-1526-1178}{https://orcid.org/0009-0009-1526-1178}}
\date{18 November 2026}

\begin{abstract}
Let $H_m=\liminf_{n\to\infty}(p_{n+m}-p_n)$. Version~2 of Kapila's preprint hexagon:2610.00419 proves $H_5\le 4\,830\,355\,416$ by a pair-penalty criterion: with certified constants, an admissible $232\,465\,000$-tuple with at most $4\,672\,314\,960$ pairs of elements further apart than $D$ gives $H_5\le D$. We construct an admissible $232\,465\,000$-tuple with $4\,672\,314\,941$ pairs further apart than $4\,817\,211\,684$, which gives $H_5\le 4\,817\,211\,684$ with the certificates of that preprint, unchanged. The tuple is obtained from the one of the preprint by putting back $375\,314$ pairs $\pm p$, removing $158\,382$ elements and adding $\pm1$; its admissibility and its pair count are checked by two independent programs.
\end{abstract}

\maketitle

\section{Result}

For $m\ge1$ let $H_m=\liminf_{n\to\infty}(p_{n+m}-p_n)$, where $p_n$ is the $n$-th prime. A set of integers is \emph{admissible} if for every prime $p$ it misses at least one residue class modulo $p$; for a set of $K$ elements it suffices to check the primes $p\le K$. For a finite set $\mathcal H$ and $D>0$ let $B_D(\mathcal H)$ be the number of pairs $\{h,h'\}\subset\mathcal H$ with $|h-h'|>D$.

Version~2 of \cite{K2} (6 November 2026) proves $H_2\le19\,844$, $H_3\le1\,357\,780$, $H_4\le82\,234\,788$ and $H_5\le4\,830\,355\,416$. For $m=5$ its final step \cite[Proposition~10.2 and Section~11]{K2} reads: an admissible tuple $\mathcal H$ of $K=232\,465\,000$ elements gives $H_5\le D$ if
\begin{equation}\label{eq:crit}
\rho\,\frac{K}{k}\,q_- - 5(1-\beta_-) - B_D(\mathcal H)\,C_+>0,
\end{equation}
with $k=232\,500\,000$, $\rho=151\,320\,927\,303\,522\,335/2^{59}$ and the certified endpoints $q_-=19.04804762745624$, $\beta_-=0.00014210693394371$, $C_+=1.491020798040\cdot10^{-14}$ printed in \cite[Section~11.1]{K2}. With these exact rationals, \eqref{eq:crit} holds if and only if $B_D(\mathcal H)\le 4\,672\,314\,960$. The certificates of \cite{K2} are used as stated; only the tuple is new. The same certificates were applied to other tuples in \cite{GH}, which gives $H_5\le4\,827\,554\,952$ (and smaller tuples for $m=2,3,4$).

\begin{theorem}\label{thm:tuple}
There is an admissible tuple $\mathcal H$ of $232\,465\,000$ elements, contained in $[-2\,427\,786\,701,\,2\,391\,510\,637]$, with $B_D(\mathcal H)=4\,672\,314\,941$ for $D=4\,817\,211\,684$.
\end{theorem}

\begin{corollary}
With the certificates of \cite{K2}, $H_5\le 4\,817\,211\,684$.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:tuple} and \eqref{eq:crit}: the left-hand side equals $2.958\ldots\cdot10^{-13}>0$ for $B_D=4\,672\,314\,941$.
\end{proof}

Version~1 of the present note gave $H_5\le4\,891\,341\,734$ with the statement $\mathrm{DHL}[234\,360\,000,6]$ of version~1 of \cite{K2}; that bound had already been improved by version~2 of \cite{K2}.

\section{The tuple}

Let $L=2\,432\,107\,459$. The certificate of \cite[Section~12.3]{K2} gives, for every prime $10^7<p\le234\,360\,000$, a residue $r_p$ modulo $p$; the parent set of \cite{K2} is $\{\pm q:\ q\ \text{prime},\ 10^7<q\le L\}$ from which the pairs $\pm p$ with $r_p=0$ ($664\,149$ of them) are deleted. We change this as follows (ancillary files):
\begin{enumerate}
\item $r_p$ is replaced by the residue given in \texttt{h5\_patches\_1.csv}, \texttt{h5\_patches\_2.csv} for $375\,483$ primes: for $375\,314$ of them $r_p=0$ in \cite{K2} and the new residue is nonzero, so the pair $\pm p$ is put back; for $169$ others a nonzero residue is replaced by another one. After this, $288\,835$ residues are $0$, all for primes $p\le 20\,894\,023$.
\item the $158\,382$ signed elements listed in \texttt{h5\_removed.csv} are removed;
\item $1$ and $-1$ are added;
\item $\mathcal H$ is the set of the remaining elements $x$ with $-2\,427\,786\,701\le x\le 2\,391\,510\,637$.
\end{enumerate}
Then $\mathcal H$ has $117\,071\,452$ negative and $115\,393\,548$ positive elements, $232\,465\,000$ in all. Every $x\in\mathcal H$ is $\pm1$ or $\pm q$ with $q$ a prime larger than $10^7$.

\begin{lemma}\label{lem:adm}
$\mathcal H$ is admissible provided that, for every prime $10^7<p\le232\,465\,000$, some class $c_p\ne0$ modulo $p$ contains no element of $\mathcal H$ whenever $\pm p\in\mathcal H$.
\end{lemma}

\begin{proof}
If $p\le10^7$, no element of $\mathcal H$ is divisible by $p$. If $10^7<p$ and $\pm p\notin\mathcal H$, the class $0$ is missed, because the only elements of the form $\pm q$ divisible by $p$ are $\pm p$. Otherwise $c_p$ is missed. The primes $p>|\mathcal H|$ need no check.
\end{proof}

The classes $c_p$ are the residues $r_p$ after step~1, except for the $1\,917\,107$ primes for which $r_p\in\{1,p-1\}$ (this class contains $1$ or $-1$); for these, $c_p$ is the smallest $c\ge2$ whose class contains no element of $\mathcal H$, computed by the verification program. Admissibility is only required for $\mathcal H$ itself, not for the whole parent set, which leaves more classes empty than in \cite{K2}; the residues of step~1 were chosen among the classes empty in $\mathcal H$, and an element was removed in step~2 when it was the only element of such a class.

\section{Verification}

\texttt{h5\_verify.py} reads the data files of the certificate bundle of \cite{K2} (its residue file and three patch files; none of its programs is run), checks the SHA-256 of \cite[Section~12.3]{K2}, applies the changes above, computes the classes $c_p$ for the primes with $r_p\in\{1,p-1\}$ (all $1\,917\,107$ are found), and runs two verifiers.
\begin{itemize}
\item Verifier A (Python, \texttt{numpy}) rebuilds $\mathcal H$ with its own sieve, checks its cardinality, checks for each of the $11\,915\,259$ primes $10^7<p\le234\,360\,000$ with $c_p\neq0$ that no element of $\mathcal H$ lies in the class $c_p$ (along the whole progression, on both sides), checks that $\pm p\notin\mathcal H$ when $r_p=0$, and counts the pairs further apart than $D$ by binary search.
\item Verifier B (C, \texttt{h5\_verifier\_B.py}, compiled by \texttt{h5\_verify.py}) rebuilds $\mathcal H$ with a sieve of one bit per integer, and for every one of the $12\,770\,635$ primes $p\le232\,465\,000$ scans the class $0$ (for $p\le10^7$) or the class $c_p$ along all its elements in $[-2\,427\,786\,701,\,2\,391\,510\,637]$; it counts the pairs further apart than $D$ with two cursors.
\end{itemize}
Both report $0$ failures, $B_D(\mathcal H)=4\,672\,314\,941$ for $D=4\,817\,211\,684$, and $4\,672\,326\,852$ pairs further apart than $D-1$ (log \texttt{h5\_verify\_run.log}; about three minutes and $5$~GB). Both verifiers reject the data when one residue is replaced by the class of an element of $\mathcal H$ (log \texttt{h5\_verify\_trap\_run.log}).

\section*{Acknowledgements and use of AI}
The computations and the writing were produced with Claude (Anthropic) under the author's direction. The bound depends on the certificates and theorems of \cite{K2}, which are used as stated and were not checked here, except for the finite data. No part of this contribution has been examined by a professional mathematician.

\end{document}